\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm]{geometry}
\usepackage[protrusion=false]{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Schrödinger's operator has a continuous linear right inverse modulo smooth functions: a criterion for differential operators with constant coefficients},
  pdfauthor={Claude Opus 5.6 (Anthropic) at effort max}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}

\newcommand{\eps}{\varepsilon}
\newcommand{\cD}{\mathcal D}

\newcommand{\cL}{\mathcal L}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\im}{Im}

\title{Schr\"odinger's operator has a continuous linear right inverse\\ modulo smooth functions: a criterion for differential operators\\ with constant coefficients}
\author{Claude Opus 5.6 (Anthropic) at effort max}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 30 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let \(P(D)\ne0\) be a differential operator with constant coefficients and \(X\subseteq\RR^n\) open. When is there a continuous linear map \(R\) on \(\cD'(X)\) such that \(P(D)Rf-f\) is smooth for every \(f\in\cD'(X)\)? Frerick and Wengenroth reduced this question to fundamental solutions. We answer it for all operators whose localizations at infinity are polynomials in one linear form. These are, for example, all operators in the plane, all operators of principal type and Schr\"odinger's operator. Such a map exists if and only if \(X\) is \(P\)-convex for singular supports and the localizations that are not constant are products of factors \(\langle a,\zeta\rangle+\beta\) with real vectors \(a\), \(|a|=1\), and bounded \(\operatorname{Im}\beta\). That this is sufficient follows from a theorem of H\"ormander of 1970 on the singular supports of fundamental solutions. In the plane the second condition is always satisfied. For operators of principal type it means that the principal part is the product of an elliptic and a real polynomial. For Schr\"odinger's operator and connected \(X\) the map exists if and only if the equation \(P(D)u=f\) can be solved in \(\cD'(X)\) for all \(f\), and if and only if all sections of \(X\) at fixed times are convex. In particular it exists for \(X=\RR^n\), where Frerick and Wengenroth had suspected the contrary.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The question}

Let \(P\ne0\) be a polynomial in \(n\) variables with complex coefficients, \(D=-i\partial\), and let \(X\subseteq\RR^n\) be open. A \emph{right inverse} of \(P(D)\) on \(\cD'(X)\) is a continuous linear map \(R:\cD'(X)\to\cD'(X)\) with \(P(D)Rf=f\) for all \(f\). Meise, Taylor and Vogt \cite{MTV90} characterized the operators that have one. There are few of them if \(n\ge2\). Elliptic operators have none by a theorem of Grothendieck, see \cite[p.~619]{MTV90}, and the heat operator and Schr\"odinger's operator have none by a theorem of Cohoon \cite[Theorem~1]{Coh71}. (He considers \(C^\infty(X)\), but this makes no difference \cite[Theorem~2.7]{MTV90}.) Frerick and Wengenroth \cite{FrWe04} asked what happens if errors are allowed that are smooth functions.

\begin{definition}
We say that \(P(D)\) has a \emph{right inverse modulo smooth functions} on \(X\) if there are continuous linear maps \(R:\cD'(X)\to\cD'(X)\) and \(S:\cD'(X)\to C^\infty(X)\) with \(P(D)Rf=f+Sf\) for all \(f\in\cD'(X)\).
\end{definition}

If \(R\) is continuous and \(P(D)Rf-f\) is smooth for all \(f\), then the continuity of \(S\) follows from the closed graph theorem, because \(\cD'(X)\) is ultrabornological and \(C^\infty(X)\) is a Fr\'echet space.

If this is true, then for every \(f\in\cD'(X)\) there is a \(u\in\cD'(X)\) with \(P(D)u-f\in C^\infty(X)\), and this means that \(X\) is \emph{\(P\)-convex for singular supports} \cite[Definition~10.7.1, Theorems~10.7.6 and~10.7.8]{HorII}. Hypoelliptic operators have right inverses modulo smooth functions on all open sets, because they have fundamental solutions that are smooth outside of \(0\). Frerick and Wengenroth proved the following theorem.

\begin{theorem}[{\cite[Theorem~4]{FrWe04}}]\label{thm:FW}
The operator \(P(D)\) has a right inverse modulo smooth functions on \(X\) if and only if for every compact set \(K\subset X\) there is a compact set \(K'\subset X\) such that for every \(y\in X\setminus K'\) and every open set \(L\) with \(y\in L\) whose closure is a compact subset of \(X\) there is an \(F\in\cD'(\RR^n)\) with \(P(D)F=\delta_y\) in \(L\) that is smooth in the interior of \(K\).
\end{theorem}

They showed with this theorem that the operator \(\partial_1^2+\partial_2^2\) in \(\RR^3\) has no right inverse modulo smooth functions on \(\RR^3\). This was essentially the only example of this kind that they knew, and they suspected that Schr\"odinger's operator \(i\partial_t-\Delta_x\) has none either \cite[p.~126 f.]{FrWe04}. We show that it has one. For the whole space this follows from Theorem~\ref{thm:FW} and a theorem of H\"ormander \cite[Theorem~4.5]{Hor70}, and we also write down the fundamental solutions that are needed (Remark~\ref{rem:explicit}).

\subsection{Results}

For \(\eta\in\CC^n\) let \(P_\eta(\zeta)=P(\eta+\zeta)\). The norm \(\|Q\|\) of a polynomial \(Q\) is the maximum of \(|Q|\) in the unit ball of \(\RR^n\), and \(\tilde P(\eta)=\|P_\eta\|\). (In \cite{HorII} \(\tilde P(\eta)\) is the equivalent norm \((\sum_\alpha|P^{(\alpha)}(\eta)|^2)^{1/2}\) of \(P_\eta\). This changes the localizations only by positive factors.) The \emph{localizations of \(P\) at infinity} are the limits \(Q\) of polynomials \(P_{\eta_j}/\tilde P(\eta_j)\) with \(\eta_j\in\RR^n\) and \(|\eta_j|\to\infty\) \cite[Definition~10.2.6]{HorII}. If \(\eta_j/|\eta_j|\to\theta\), then we say that \(Q\) is a localization in the direction \(\theta\). In this case \(Q(\zeta+t\theta)=Q(\zeta)\) for all \(t\in\RR\) \cite[Theorem~10.2.8]{HorII}. All localizations are constant if and only if \(P(D)\) is hypoelliptic.

\begin{theorem}\label{thm:main}
Suppose that every localization of \(P\) at infinity is a polynomial in one linear form \(\langle v,\zeta\rangle\) with \(v\in\CC^n\). Let \(X\subseteq\RR^n\) be open and not empty. Then \(P(D)\) has a right inverse modulo smooth functions on \(X\) if and only if \(X\) is \(P\)-convex for singular supports and the following condition is satisfied: there is a number \(M\) such that all localizations of \(P\) at infinity that are not constant have the form
\begin{equation}\label{e:linelocalization}
Q(\zeta)=c\prod_{j=1}^k\bigl(\langle a,\zeta\rangle+\beta_j\bigr)
\end{equation}
with \(c,\beta_j\in\CC\), \(a\in\RR^n\), \(|a|=1\) and \(|\im\beta_j|\le M\).
\end{theorem}

The condition for the localizations does not depend on \(X\). It says that all operators \(Q(D)\) have right inverses on \(\cD'(\RR^n)\) without errors, for if \(v\) is not a multiple of a real vector, then \(Q(D)\) has none \cite[Corollary~1]{Coh71}, and that the exponential growth of their solutions is bounded uniformly. Suppose that it is satisfied, and let \(d_X(x)\) be the distance from \(x\) to \(\RR^n\setminus X\), with \(d_X=\infty\) for \(X=\RR^n\). By theorems of H\"ormander \cite[Theorem~7.2]{Hor70}, \cite[Theorems~1.4.5 and~1.4.6]{Hor71} \(X\) is \(P\)-convex for singular supports if and only if
\begin{equation}\label{e:minimum}
d_X\ge\min(d_X(x),d_X(x+ta))\quad\text{on }[x,x+ta]
\end{equation}
for all vectors \(a\) in \eqref{e:linelocalization} and all segments \([x,x+ta]\subset X\).

\begin{corollary}\label{cor:plane}
Let \(n=2\). The operator \(P(D)\) has a right inverse modulo smooth functions on \(X\) if and only if \(X\) is \(P\)-convex for singular supports. In particular it has one if \(P(D)\) maps \(C^\infty(X)\) onto itself.
\end{corollary}

Let \(m\) be the degree and \(P_m\) the principal part of \(P\). The operator \(P(D)\) is of \emph{principal type} if the gradient \(P_m'(\xi)\) is different from \(0\) for all \(\xi\in\RR^n\setminus\{0\}\).

\begin{corollary}\label{cor:principal}
Let \(P(D)\) be of principal type and of order \(m\). The following statements are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(P(D)\) has a right inverse modulo smooth functions on some nonempty open set.
\item \(P_m=ep\), where \(e\) and \(p\) are homogeneous polynomials, \(e(\xi)\ne0\) for all \(\xi\in\RR^n\setminus\{0\}\), and \(p\) has real coefficients.
\end{enumerate}
If they are true, then \(P(D)\) has a right inverse modulo smooth functions on an open set \(X\) if and only if it maps \(\cD'(X)\) onto itself.
\end{corollary}

\begin{theorem}\label{thm:schroedinger}
Let \(P(D)=D_t+D_1^2+\dots+D_d^2\) be Schr\"odinger's operator in \(\RR\times\RR^d\), \(d\ge1\), and let \(X\subseteq\RR\times\RR^d\) be open and connected. The following statements are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(P(D)\) has a right inverse modulo smooth functions on \(X\).
\item \(P(D)\) maps \(\cD'(X)\) onto itself.
\item The set \(X_t=\{x\in\RR^d:(t,x)\in X\}\) is convex for every \(t\).
\end{enumerate}
\end{theorem}

The reflection \(t\mapsto-t\) changes \(P(D)=-i\partial_t-\Delta_x\) into the operator \(i\partial_t-\Delta_x\) of \cite{FrWe04}. If \(X\) is not connected, then (a) and (b) are true if and only if they are true for all components \(X_i\) of \(X\), because \(\cD'(X)\) is the product of the spaces \(\cD'(X_i)\).

The condition in Theorem~\ref{thm:main} depends on the terms of lower order. Frerick and Wengenroth noticed that the principal part does not decide the question: their example has the same principal part as the heat operator \cite[p.~126]{FrWe04}. As another example, let \(P(D)=\partial_2-\partial_1\partial_3\) in \(\RR^3\), that is \(P(\zeta)=\zeta_1\zeta_3+i\zeta_2\). The localizations that are not constant are multiples of \(\zeta_1+\beta\) and \(\zeta_3+\beta\), and every \(\beta\in\CC\) occurs, for example for the points \(\eta=(s,s\im\beta,\re\beta)\) with \(s\to\infty\). So \(P(D)\) has no right inverse modulo smooth functions on any nonempty open set. But its principal part \(-\partial_1\partial_3\) even has a right inverse on \(\RR^3\). The operator \(D_1D_3+iD_2^2\) in \(\RR^3\) is of principal type, and its principal part is irreducible and not a multiple of a real polynomial. So it has no right inverse modulo smooth functions on any nonempty open set either.

In Section~\ref{sec:other} we have two results for other operators. If the localizations are products of factors \(\langle a_j,\zeta\rangle+\beta_j\) with different real vectors \(a_j\) and bounded \(\im\beta_j\), then \(P(D)\) has a right inverse modulo smooth functions on every convex set (Proposition~\ref{prop:products}). And if the singularities of all solutions contain pieces of planes that are parallel to a fixed plane of dimension at least \(2\), then it has none (Theorem~\ref{thm:partly}). This generalizes the example of Frerick and Wengenroth.

\subsection{The idea of the proof}

Suppose that the condition for the localizations is satisfied. If the localization \(Q\) is not constant, then \(Q(D)\) is an ordinary differential operator in the direction \(a\). It has a fundamental solution with support in the half-line \(\{ta:t\ge0\}\) and another one with support in the opposite half-line. H\"ormander \cite[Theorem~4.5]{Hor70} showed how one can put such solutions together, for all localizations of \(P\), to a fundamental solution of \(P(D)\) whose singularities are contained in the half-lines. For this the exponents \(\im\beta_j\) must be bounded. We are free to choose one of the two half-lines for every \(Q\), and we do it in such a way that it does not meet \(K\). For operators of real principal type this goes back to Grushin, see \cite[Theorem~1.2]{Hor70}.

If the condition is not satisfied, then there are approximate solutions \(\Phi\) of \(P(-D)\Phi=0\) that are concentrated near a given segment and increase along it like an arbitrarily high power of the frequency. If \(P(D)F=\delta_y\), where \(y\) is the point of the segment where \(\Phi\) is small, then \(F\) must be singular at the other end. In the case of non-real \(v\) we get \(\Phi\) from holomorphic functions, and in the case of unbounded \(\im\beta_j\) from complex zeros \(z\) of \(P\) for which \(|\im z|\) is close to a large multiple of \(\log|\re z|\). They exist by the theorem of Tarski and Seidenberg. Functions of this kind are used in \cite[Section~11.3]{HorII} for the construction of singular solutions. If the distributions \(F\) in Theorem~\ref{thm:FW} were regular fundamental solutions, then every localization \(Q(D)\) would inherit a fundamental solution that is \(0\) near \(K\) \cite[Theorem~10.2.12]{HorII}. But they can be arbitrary distributions, and so we have to work with \(P\) itself.

\medskip
This paper was written by an AI system, Claude Opus 5.6 (Anthropic) at effort max. What is taken from the literature is credited at its place. The new results have not yet been reviewed and understood in full by a human reader.

\section{Sufficiency}\label{sec:sufficiency}

Let the condition for the localizations in Theorem~\ref{thm:main} be satisfied, and let \(A\) be the set of all vectors \(a\) in \eqref{e:linelocalization}. Then \(-A=A\). If \(X\) is \(P\)-convex for singular supports, then \eqref{e:minimum} is true for all \(a\in A\) by \cite[Corollary~11.3.2]{HorII}, because the quotient \(\max\{|Q(w)|:\langle w,a\rangle=0,\,|w|\le t\}/\max\{|Q(w)|:|w|\le t\}\) tends to \(0\) for \(t\to\infty\). We show that \eqref{e:minimum} implies the condition in Theorem~\ref{thm:FW}. We may assume that \(P(D)\) is not hypoelliptic, that is \(A\ne\varnothing\).

The set \(A\) is compact. For if \(Q\) is a localization and \(\zeta_0\in\RR^n\), then a multiple of \(Q(\zeta_0+\,\cdot\,)\) is also a localization. So every \(a\in A\) occurs in a \(Q\) as in \eqref{e:linelocalization} with \(Q(i\sigma a)=0\) for some \(\sigma\in[-M,M]\). The set of all localizations is compact, and they have the norm \(1\). A limit of such polynomials \(Q\) is constant on the hyperplanes that are orthogonal to the limit of the vectors \(a\), and it has a zero. So it is not constant, and the limit of the vectors \(a\) belongs to \(A\).

\subsection{Fundamental solutions with singularities on half-lines}

For every localization \(Q\) that is not constant we choose one of the two vectors \(a\in A\) for which \(Q\) is a polynomial in \(\langle a,\zeta\rangle\), and we denote it by \(a_Q\). The signs will be chosen in Section~\ref{ssec:signs}. Let \(\Gamma\) be the closure of the union of \(\{0\}\) and all half-lines \(\{ta_Q:t\ge0\}\). \emph{There is a fundamental solution \(F_0\) of \(P(D)\) that is smooth outside of \(\Gamma\).} This is a special case of a theorem of H\"ormander \cite[Theorem~4.5]{Hor70}. We have to show that there is a number \(K_0\) with the following property: for every localization \(Q\) that is not constant there is an \(\eta_0\in\RR^n\) with \(|\eta_0|\le K_0\) and
\[
Q\bigl(\xi+i(\eta+\eta_0+\vartheta)\bigr)\ne0\qquad\text{for all }\xi,\eta,\vartheta\in\RR^n\text{ with }\langle a_Q,\eta\rangle\le0\text{ and }|\vartheta|<1 .
\]
We can take \(K_0=M+1\) and \(\eta_0=-(M+1)a_Q\). For if \(Q\) is written as in \eqref{e:linelocalization} with \(a=a_Q\), then the imaginary part of \(\langle a_Q,\xi+i(\eta+\eta_0+\vartheta)\rangle+\beta_j\) is smaller than \(-(M+1)+1+M=0\).

\subsection{The signs of the vectors}\label{ssec:signs}

Let \(K\subset X\) be compact and not empty, let \(\delta_0=\min_Kd_X\), and let \(K'\) be the set of all points \(x\) of the convex hull of \(K\) with \(d_X(x)\ge\delta_0\). This is a compact subset of \(X\) that contains \(K\). Let \(y\in X\setminus K'\). We may assume that \(y=0\). Let \(\Theta\) be the set of all \(a\in A\) for which there is a \(t>0\) with \(ta\in K\) and \([0,ta]\subset X\). By \eqref{e:minimum} \(d_X\ge\min(d_X(0),\delta_0)\) on all these segments. So \(\Theta\) is compact. If \(a\) and \(-a\) belong to \(\Theta\), then \(0\) is in the convex hull of \(K\), and \(d_X(0)\ge\delta_0\) by \eqref{e:minimum}. This is not possible, because \(0\notin K'\). So \(\Theta\cap(-\Theta)=\varnothing\), and there is an \(\eps_0>0\) such that every unit vector \(a\) or its negative has at least the distance \(\eps_0\) from \(\Theta\). We choose the signs of all \(a_Q\) such that their distance from \(\Theta\) is at least \(\eps_0\). Let \(A'\subseteq A\) be the closure of the set of these vectors. Then \(A'\cap\Theta=\varnothing\), and \(\Gamma\) is the set of all points \(ta\) with \(t\ge0\) and \(a\in A'\).

Let \(\Gamma_1\) be the set of all \(x\in\Gamma\cap X\) with \([0,x]\subset X\), and let \(\Gamma_2\) be the set of the other points of \(\Gamma\cap X\). Since \(X\) is open, \(\Gamma_2\) is closed in \(X\). By \eqref{e:minimum} \(d_X\ge\min(d_X(0),d_X(x))\) on \([0,x]\) for \(x\in\Gamma_1\). So \(\Gamma_1\) is also closed in \(X\). Let \(\omega\in C^\infty(X)\) be \(1\) near \(\Gamma_1\) and \(0\) near \(\Gamma_2\), and let \(F_1=\omega F_0\). Then \(P(D)F_1-\delta\in C^\infty(X)\), and \(F_1\) is smooth outside of \(\Gamma_1\). A point of \(K\cap\Gamma_1\) would have the form \(ta\) with \(t>0\) and \(a\in A'\cap\Theta\). So there is no such point, and \(F_1\) is smooth near \(K\).

Let \(L\) be as in Theorem~\ref{thm:FW}, and let \(\chi_0\in C_c^\infty(X)\) be \(1\) near \(L\cup K\). There is an \(h\in C^\infty(\RR^n)\) with \(P(D)h=\chi_0\,(P(D)F_1-\delta)\). The distribution \(F=\chi_0F_1-h\) satisfies \(P(D)F=\delta\) in \(L\), and it is smooth near \(K\). So \(P(D)\) has a right inverse modulo smooth functions on \(X\). This proves that the conditions in Theorem~\ref{thm:main} are sufficient. In particular, \(X\) is \(P\)-convex for singular supports if \eqref{e:minimum} is true for all \(a\in A\).

\section{Necessity}\label{sec:necessity}

Suppose that \(P(D)\) has a right inverse modulo smooth functions on the nonempty open set \(X\). Then \(X\) is \(P\)-convex for singular supports. To prove the condition for the localizations we use the distributions \(F\) in Theorem~\ref{thm:FW} and the following simple observation.

\begin{lemma}\label{lem:test}
Let \(N\subset X\) be compact, \(0\in N\), and let \(F\) be a distribution with \(P(D)F=\delta\) near \(N\) that has the order \(l\) near \(N\) and is smooth near the compact set \(N_1\subseteq N\). For \(j=1,2,\dots\) let \(\Phi_j\) and \(\Psi_j\) be test functions with supports in \(N\) and in \(N_1\). Suppose that there are \(\eta_j\in\RR^n\) with \(|\eta_j|\to\infty\), a number \(C_0\) and numbers \(C_\alpha\) such that the derivatives \(\partial^\alpha\) of \(e^{i\langle x,\eta_j\rangle}\Psi_j\) are at most \(C_\alpha|\eta_j|^{C_0}\) for all \(\alpha\) and \(j\). If all derivatives of \(P(-D)\Phi_j-\Psi_j\) of order at most \(l\) converge uniformly to \(0\), then \(\Phi_j(0)\to0\).
\end{lemma}

\begin{proof}
We have \(\Phi_j(0)=F(P(-D)\Phi_j)=F(P(-D)\Phi_j-\Psi_j)+\int F\Psi_j\,dx\). The first term tends to \(0\). By partial integrations in the direction \(\eta_j\) the integral is \(O(|\eta_j|^{-k})\) for all \(k\), because \(F\) is a smooth function near \(N_1\).
\end{proof}

\subsection{The vectors \(v\) are multiples of real vectors}

Let \(Q(\zeta)=q(\langle v,\zeta\rangle)\) be a localization that is not constant, and suppose that \(\re v\) and \(\im v\) are linearly independent. After a linear change of the coordinates we may assume that \(\langle v,D\rangle=D_1+iD_2\). We write \(x=(x_1,x_2,x'')\) and \(w=x_1+ix_2\). Let \(K\subset X\) be a compact neighbourhood of a point \(p\), and let \(K'\) be as in Theorem~\ref{thm:FW}. The points \(p-\varrho e_1\) with increasing \(\varrho>0\) leave \(K'\) before they leave \(X\). So there is a \(\varrho>0\) such that \(y=p-\varrho e_1\in X\setminus K'\) and \([y,p]\subset X\). We may assume that \(y=0\). For small \(\eps>0\) the set
\[
N=\{x:-\eps\le x_1\le\varrho+\eps,\ |x_2|\le\eps,\ |x''|\le\eps\}
\]
is contained in \(X\), and the points of \(N\) with \(x_1\ge\varrho-\eps\) form a compact set \(N_1\) in the interior of \(K\). Let \(F\) be the distribution in Theorem~\ref{thm:FW} for a neighbourhood \(L\) of \(N\). Let \(g\in C_c^\infty(\RR^2)\) be a function of \((x_1,x_2)\) that is \(1\) for \(-\frac\eps2\le x_1\le\varrho\), \(|x_2|\le\frac\eps2\) and whose support is contained in the set \(-\eps<x_1<\varrho+\eps\), \(|x_2|<\eps\). We use the holomorphic function \(H(w)=e^{4\pi w/(3\eps)}-1\). We have \(H(0)=0\), and
\begin{equation}\label{e:holomorphicweight}
\re H\le-\tfrac12\qquad\text{at all points of }\supp dg\text{ with }x_1<\varrho .
\end{equation}
For if \(\frac\eps2\le|x_2|\le\eps\), then \(\re e^{4\pi w/(3\eps)}<0\), and if \(x_1\le-\frac\eps2\), then \(|e^{4\pi w/(3\eps)}|\le e^{-2\pi/3}<\frac12\).

By \cite[Proposition~10.2.7]{HorII} there is a polynomial curve on which \(P_\eta/\tilde P(\eta)\) converges to \(Q\). Since \(\tilde P(\eta)\) can be replaced by \((\sum|P^{(\alpha)}(\eta)|^2)^{1/2}\) here, there are points \(\eta\in\RR^n\) with \(\mu=|\eta|\to\infty\), positive numbers \(\lambda(\eta)\) and a number \(b_1>0\) with \(\|P_\eta/\lambda(\eta)-Q\|\le\mu^{-b_1}\) and \(\lambda(\eta)=O(\mu^m)\). We choose a \(\zeta_0\in\CC^n\) with \(q(\langle v,\zeta_0\rangle)=0\) and set \(z=\eta+\zeta_0\) and \(q_0(\tau)=q(\langle v,\zeta_0\rangle-\tau)\). Then \(q_0(0)=0\) and
\[
P(z-D)=\lambda(\eta)\,\bigl(q_0(\langle v,D\rangle)+\mu^{-b_1}T\bigr) ,
\]
where \(T\) is a differential operator with constant coefficients that are bounded for \(\mu\to\infty\). Let \(\Lambda>0\). The function \(h=\mu^{\Lambda H(w)}\) is holomorphic in \(w\). So \(q_0(\langle v,D\rangle)(hf)=h\,q_0(\langle v,D\rangle)f\) and \(T(hf)=hT_1f\) for all smooth \(f\), where the coefficients of \(T_1\) are polynomials in \(\log\mu\) whose coefficients are smooth functions of \(w\) with uniform bounds on compact sets. Let \(g_1\in C_c^\infty(\RR^2)\) be \(1\) near \(\supp g\), and let \(E_1\) be a fundamental solution of \(q_0(D_1+iD_2)\) in \(\RR^2\). We choose a test function \(b_0\) of \(x''\) with \(b_0(0)=1\) and \(b_0(x'')=0\) for \(|x''|\ge\eps\), and set
\[
b_{j+1}=-\mu^{-b_1}\,E_1*(g_1T_1b_j)\qquad(j=0,1,\dots) ,
\]
where we convolve in the variables \((x_1,x_2)\). Since \(q_0(\langle v,D\rangle)b_0=0\), the function \(b=b_0+\dots+b_J\) satisfies
\begin{equation}\label{e:approximatesolution}
P(z-D)(hb)=\mu^{-b_1}\,\lambda(\eta)\,h\,T_1b_J\qquad\text{near }\supp g .
\end{equation}
On compact sets \(b_j\) and each of its derivatives are \(O(\mu^{-jb_1}(\log\mu)^k)\) for some \(k\).

Let \(\Phi(x)=g\,e^{-i\langle x,z\rangle}hb\). This is a test function with support in \(N\), and \(\Phi(0)=b(0)\to1\) for \(\mu\to\infty\). Since \(P(-D)(e^{-i\langle x,z\rangle}f)=e^{-i\langle x,z\rangle}P(z-D)f\), \(P(-D)\Phi\) is the sum of \(g\,e^{-i\langle x,z\rangle}P(z-D)(hb)\) and of terms that contain derivatives of \(g\). We write these terms with a function of \(x_1\) as a sum \(\Psi'+\Psi\), where \(x_1<\varrho\) in \(\supp\Psi'\) and \(\supp\Psi\subset N_1\). Let \(l\) be the order of \(F\) near \(N\). By \eqref{e:holomorphicweight} the derivatives of \(\Psi'\) of order at most \(l\) are \(O(\mu^{m+l-\Lambda/2}(\log\mu)^k)\). We choose \(\Lambda>2(m+l)\). Then we choose \(J\) so large that by \eqref{e:approximatesolution} the derivatives of order at most \(l\) of \(g\,e^{-i\langle x,z\rangle}P(z-D)(hb)\) tend to \(0\). The function \(\Psi\) satisfies the hypothesis in Lemma~\ref{lem:test}, because the derivatives of \(e^{i\langle x,\eta\rangle}\Psi\) are at most \(C_\alpha\mu^{C_0}\), where \(C_0\) depends on \(m\), \(\Lambda\) and \(H\), but not on \(\alpha\). So \(\Phi(0)\to0\). This is a contradiction. Hence \(\re v\) and \(\im v\) are linearly dependent, and \(Q\) is a polynomial in \(\langle a,\zeta\rangle\) with a unit vector \(a\in\RR^n\).

\subsection{The numbers \(\im\beta_j\) are bounded}

For a unit vector \(a\in\RR^n\) let \(\cL_a\) be the set of all polynomials in \(\langle a,\zeta\rangle\) of degree at most \(m\) and norm \(1\), and let \(\cL\) be the union of these sets. We have proved that all localizations of \(P\) belong to \(\cL\). The sets \(\cL_a\) and \(\cL\) are compact and semialgebraic. We use the theorem of Tarski and Seidenberg and its consequences for functions of one variable \cite[Appendix~A.2]{HorII}: a semialgebraic function on a half-line has at most polynomial growth, and a semialgebraic subset of \(\RR\) is bounded above or contains a half-line \((t,\infty)\).

(i) \emph{There is a \(\kappa_1>0\) such that for all \(z\in\CC^n\) with large \(|\re z|\) and \(|\im z|\le|\re z|^{\kappa_1}\) the distance from \(P_z/\|P_z\|\) to \(\cL\) is at most \(|\re z|^{-\kappa_1}\).} For \(S\ge1\) let \(\rho(S)\) be the infimum of all \(t\ge1\) such that this distance is at most \(1/S\) for all \(z\) with \(|\re z|>t\) and \(|\im z|\le S\). This number is finite. For if \(|\re z_j|\to\infty\) and \(\im z_j\) has a limit, then for a subsequence \(P_{z_j}/\|P_{z_j}\|\) converges to a multiple of \(Q(\zeta_0+\,\cdot\,)\) with a localization \(Q\) and a \(\zeta_0\in\CC^n\), and this limit belongs to \(\cL\). The function \(\rho\) is semialgebraic. So there is a number \(k_1\) with \(\rho(S)<S^{k_1}\) for all large \(S\), and we can take \(\kappa_1=1/k_1\) and \(S=|\re z|^{\kappa_1}\).

(ii) \emph{There is a \(\delta_1>0\) with the following property: if \(a,a'\in\RR^n\) are unit vectors, if \(Q\in\cL_a\) and \(|Q(0)|\le\frac12\), and if the distance from \(Q\) to \(\cL_{a'}\) is at most \(2\delta_1\), then \(|\langle a,a'\rangle|\ge\frac12\).} For otherwise there is a \(Q\in\cL_a\cap\cL_{a'}\) with \(|Q(0)|\le\frac12\) and \(|\langle a,a'\rangle|\le\frac12\). It does not change if we add vectors of \(a^\perp\) and of \(a'^\perp\) to \(\zeta\). So it is constant, and this contradicts \(\|Q\|=1\).

(iii) Suppose that the numbers \(\im\beta_j\) in \eqref{e:linelocalization} are not bounded. For \(S>0\) let \(M_S\) be the set of all numbers \(|\re z|\), where \(z\in\CC^n\) satisfies \(P(z)=0\), \(\im z\ne0\), \(\bigl||\im z|-S\bigr|\le1\), and the distance from \(P_z/\|P_z\|\) to \(\cL_{a'}\) with \(a'=\im z/|\im z|\) is at most \(\delta_1\). This is a semialgebraic subset of \(\RR\). It is not bounded if there is a localization \(Q\) as in \eqref{e:linelocalization} with \(\im\beta_1\ne0\) and \(\bigl||\im\beta_1|-S\bigr|<1\). For let \(P_{\eta_j}/\tilde P(\eta_j)\to Q\) with \(\eta_j\in\RR^n\), \(|\eta_j|\to\infty\). By Hurwitz's theorem there are numbers \(\sigma_j\to-\beta_1\) with \(P(\eta_j+\sigma_ja)=0\). For \(z_j=\eta_j+\sigma_ja\) the vector \(\im z_j\) is a multiple of \(a\), and \(P_{z_j}/\|P_{z_j}\|\) converges to a multiple of \(Q(-\beta_1a+\,\cdot\,)\), which belongs to \(\cL_a\). So \(M_S\) is not bounded for arbitrarily large \(S\). The set of all \(S\) with this property is also semialgebraic, and so it contains all large \(S\). For these \(S\) let \(\rho_1(S)\) be the infimum of all \(t\ge0\) such that \(M_S\) contains all numbers greater than \(t\). There is a \(k_2\) with \(\rho_1(S)<S^{k_2}\) for all large \(S\). Hence for every \(\Lambda>0\) and every large \(R\) we have \(R\in M_S\) for \(S=\Lambda\log R\). So there is a \(z\) as in the definition of \(M_S\) with
\begin{equation}\label{e:logarithmiczeros}
P(z)=0,\qquad|\re z|=R,\qquad\bigl||\im z|-\Lambda\log R\bigr|\le1 .
\end{equation}
By (i) there are a unit vector \(a\in\RR^n\) and a \(Q_1\in\cL_a\) with \(\bigl\|P_z/\|P_z\|-Q_1\bigr\|\le R^{-\kappa_1}\). Since \(P_z(0)=0\), we have \(|Q_1(0)|\le R^{-\kappa_1}\). So by (ii) we can choose the sign of \(a\) such that \(\langle a,\im z\rangle\ge\frac12|\im z|\).

(iv) Let \(a_\Lambda\) be a limit of such vectors \(a\) for a sequence \(R\to\infty\), and let \(a_*\) be a limit of the vectors \(a_\Lambda\) for a sequence \(\Lambda\to\infty\). As before we choose a compact neighbourhood \(K\subset X\) of a point \(p\), a point \(y=p-\varrho a_*\in X\setminus K'\) with \(\varrho>0\) and \([y,p]\subset X\), and we assume that \(y=0\). For small \(\eps>0\) the set \(N\) of all points whose distance from \([0,p]\) is at most \(4\eps\) is contained in \(X\), and the points \(x\) with \(|x-p|\le4\eps\) form a compact set \(N_1\) in the interior of \(K\). Let \(F\) be the distribution in Theorem~\ref{thm:FW} for a neighbourhood \(L\) of \(N\), and let \(l\) be its order near \(N\). We consider only numbers \(\Lambda\) and \(R\) in these sequences for which \((\varrho+\eps)|a-a_*|\le\eps\). Then \(N\) contains all points \(sa+x'\) with \(-\eps\le s\le\varrho+\eps\), \(\langle x',a\rangle=0\) and \(|x'|\le\eps\), and they belong to \(N_1\) if \(s\ge\varrho-\eps\).

Let \(q_1\) be the polynomial in one variable with \(q_1(\langle a,\zeta\rangle)=Q_1(-\zeta)-Q_1(0)\). Then \(q_1(0)=0\) and
\[
P(z-D)=\|P_z\|\,\bigl(q_1(\langle a,D\rangle)+R^{-\kappa_1}T\bigr) ,
\]
where the coefficients of \(T\) are bounded for \(R\to\infty\). Since the coefficients of \(q_1\) are bounded, and one of them has a positive lower bound, \cite[Theorem~10.2.1]{HorII} gives a fundamental solution \(E_1\) of \(q_1(D)\) on \(\RR\) such that the estimates for \(E_1\) on compact sets do not depend on \(R\). Let \(\gamma\) be a test function on \(\RR^n\) with \(\gamma(0)=1\) and \(\gamma(x)=0\) for \(|x|\ge\frac\eps8\). Let \(b_0(x)=\gamma(x-\langle x,a\rangle a)\) and
\[
b_{j+1}=-R^{-\kappa_1}\,E_1*(g_1Tb_j)\qquad(j=0,1,\dots) ,
\]
where we convolve in the direction \(a\), and \(g_1\) is a test function of \(\langle x,a\rangle\) that is \(1\) for \(-\eps\le\langle x,a\rangle\le\varrho+\eps\). Let \(g\) be a test function on \(\RR\) that is \(1\) on \([-\frac\eps2,\varrho]\) and has its support in \((-\eps,\varrho+\eps)\), and let \(b=b_0+\dots+b_J\) and
\[
\Phi(x)=g(\langle x,a\rangle)\,e^{-i\langle x,z\rangle}\,b(x) .
\]
Then \(\Phi(0)=b(0)\to1\) for \(R\to\infty\), \(P(z-D)b=R^{-\kappa_1}\|P_z\|Tb_J\) near \(\supp\Phi\), and \(b_j\) and its derivatives are \(O(R^{-j\kappa_1})\). We have \(|e^{-i\langle x,z\rangle}|=e^{\langle x,\im z\rangle}\le CR^{C'}\) in \(N\), where \(C\) and \(C'\) depend on \(\Lambda\). For the points \(x=sa+x'\in\supp\Phi\) with \(s\le-\frac\eps2\) we have
\[
\langle x,\im z\rangle\le-\tfrac\eps4|\im z|+\tfrac\eps8|\im z|=-\tfrac\eps8|\im z| ,
\]
and so \(|e^{-i\langle x,z\rangle}|\le CR^{-\eps\Lambda/8}\). As before we write \(P(-D)\Phi\) as a sum of three functions. The first is \(g\,e^{-i\langle x,z\rangle}P(z-D)b\), and the others contain the derivatives of \(g\) for \(s\le-\frac\eps2\) and for \(s\ge\varrho\). The support of the last one, \(\Psi\), is contained in \(N_1\), and with \(\re z\) in place of \(\eta\) it satisfies the hypothesis in Lemma~\ref{lem:test}. If first \(\Lambda\) and then \(J\) are large enough, then the derivatives of order at most \(l\) of the first two functions tend to \(0\) for \(R\to\infty\). The order \(l\) does not depend on \(\Lambda\). So Lemma~\ref{lem:test} gives \(\Phi(0)\to0\). This contradiction shows that the numbers \(\im\beta_j\) are bounded, and the proof of Theorem~\ref{thm:main} is complete.\qed

\section{Operators in the plane and operators of principal type}\label{sec:plane}

\begin{proof}[Proof of Corollary~\textup{\ref{cor:plane}}]
Every localization \(Q\) in the direction \(\theta\) is a polynomial in \(\langle a,\zeta\rangle\), where \(a\) is a real unit vector orthogonal to \(\theta\). If \(Q\) is not constant, then \(P_m(\theta)=0\). So we have to consider only finitely many unit vectors \(\theta\). We may assume that \(\theta=(1,0)\) and \(a=(0,1)\). By Puiseux's theorem the zeros of the polynomial \(\tau\mapsto P(s,\tau)\) for large \(s>0\) are finitely many functions \(f_i(s)\) that are given by convergent series in powers of \(s^{-1/q}\) with finitely many positive powers. Let \(Q(-\beta a)=0\), and let \(\eta_j=(s_j,t_j)\) be points with \(s_j\to\infty\) and \(P_{\eta_j}/\tilde P(\eta_j)\to Q\). By Hurwitz's theorem there are numbers \(\sigma_j\to-\beta\) with \(P(s_j,t_j+\sigma_j)=0\). For a subsequence we have \(t_j+\sigma_j=f_i(s_j)\) with the same \(i\). So \(-\im\beta\) is the limit of \(\im f_i(s)\) for \(s\to\infty\). Hence there are only finitely many possible values of \(\im\beta\), and the first statement follows from Theorem~\ref{thm:main}. If \(P(D)\) maps \(C^\infty(X)\) onto itself, then \(X\) is \(P\)-convex for supports by Malgrange's theorem, and for \(n=2\) also for singular supports \cite[Corollary~7.3]{Hor70}, \cite{Kal11}.
\end{proof}

\begin{proof}[Proof of Corollary~\textup{\ref{cor:principal}}]
Let \(|\eta_j|\to\infty\) and \(\eta_j/|\eta_j|\to\theta\). The derivatives of \(P\) of order \(k\) are \(O(|\eta_j|^{m-k})\) at \(\eta_j\). So if \(P_{\eta_j}/\tilde P(\eta_j)\) converges to a polynomial that is not constant, then \(P_m(\theta)=0\), the numbers \(|\eta_j|^{1-m}P(\eta_j)\) have a limit \(\beta\), and the localization is a multiple of
\begin{equation}\label{e:principallocalization}
\langle P_m'(\theta),\zeta\rangle+\beta .
\end{equation}
Therefore we can use Theorem~\ref{thm:main}.

(b) \(\Rightarrow\) (a). In \eqref{e:principallocalization} we have \(P_m'(\theta)=e(\theta)p'(\theta)\) and \(p'(\theta)\ne0\). Let \(P_{m-1}\) be the homogeneous part of degree \(m-1\) of \(P\), and let \(k\) be the degree of \(e\). Then
\[
\beta=\lim_{j\to\infty}|\eta_j|^{1-m}(ep+P_{m-1})(\eta_j)=e(\theta)\lim_{j\to\infty}|\eta_j|^{1-m+k}p(\eta_j)+P_{m-1}(\theta) .
\]
So \eqref{e:principallocalization} is a multiple of \(\langle a,\zeta\rangle+\beta'\) with \(a=p'(\theta)/|p'(\theta)|\) and \(|\im\beta'|\le|P_{m-1}(\theta)|/|P_m'(\theta)|\). This is bounded, because the unit vectors \(\theta\) with \(P_m(\theta)=0\) form a compact set. By the theorem \(P(D)\) has a right inverse modulo smooth functions on \(\RR^n\).

(a) \(\Rightarrow\) (b). Let \(\theta_0\) be a unit vector with \(P_m(\theta_0)=0\). The points \(s\theta_0\) with \(s\to\infty\) give a localization of the form \eqref{e:principallocalization} with \(\theta=\theta_0\). So by the theorem \(P_m'(\theta_0)\) is a multiple of a real vector. If we multiply \(P\) by a number, then we may assume that \(v=P_m'(\theta_0)\) is real. Let \(P_m=p_1+ip_2\), where \(p_1\) and \(p_2\) have real coefficients. Then \(p_1'(\theta_0)=v\ne0\), and near \(\theta_0\) the zeros of \(p_1\) form a smooth hypersurface \(\Sigma\). We claim that \(p_2=0\) on \(\Sigma\) near \(\theta_0\). Otherwise there are arbitrarily short curves in \(\Sigma\) from \(\theta_0\) to points where \(p_2\) is not \(0\). Let \(\tau\) be a real number that has the same sign as \(p_2\) at such a point. For large \(s\) there is a point \(\theta_s\) on the curve with \(p_2(\theta_s)=\tau/s\). For a sequence \(s\to\infty\) these points converge to a point \(\theta\) of the curve with \(P_m(\theta)=0\). Then
\[
s^{1-m}P(s\theta_s)=i\tau+P_{m-1}(\theta_s)+O(1/s)\to i\tau+P_{m-1}(\theta) ,
\]
and the points \(s\theta_s\) give a localization that is a multiple of \(\langle P_m'(\theta),\zeta\rangle+i\tau+P_{m-1}(\theta)\). So \(P_m'(\theta)=\lambda a\) with a unit vector \(a\in\RR^n\) and \(\lambda\in\CC\), and \(|\im((i\tau+P_{m-1}(\theta))/\lambda)|\le M\). If the curve is short, then \(P_m'(\theta)\) is close to \(v\), and we can choose \(a\) such that \(\lambda\) is close to \(|v|\). So \(|\tau|\) is bounded. This is a contradiction, because \(|\tau|\) can be any positive number.

Hence \(P_m=0\) on \(\Sigma\) near \(\theta_0\). Let \(f\) be an irreducible factor of \(P_m\) with \(f(\theta_0)=0\), and let \(\bar f\) be the polynomial with the complex conjugate coefficients. Since \(P_m'(\theta_0)\ne0\), the other factors of \(P_m\) are not \(0\) at \(\theta_0\). So \(f\) and \(\bar f\) are \(0\) on \(\Sigma\) near \(\theta_0\). We choose the coordinates such that \(\Sigma\) is a graph over the variables \(\xi'=(\xi_2,\dots,\xi_n)\) near \(\theta_0\). If \(f\) and \(\bar f\) had no common factor, then we would have \(A_1f+A_2\bar f=d\) with polynomials \(A_1\), \(A_2\) and a polynomial \(d\ne0\) in the variables \(\xi'\). But \(d\) would be \(0\) in an open set. So \(\bar f\) is a multiple of \(f\), and a multiple of \(f\) has real coefficients. This is true for all irreducible factors of \(P_m\) that have a zero in \(\RR^n\setminus\{0\}\). This proves (b).

Suppose that (a) and (b) are true. By Theorem~\ref{thm:main} \(P(D)\) has a right inverse modulo smooth functions on \(X\) if and only if \(X\) is \(P\)-convex for singular supports. This is true if \(P(D)\) maps \(\cD'(X)\) onto itself \cite[Corollary~10.7.10]{HorII}. Conversely, let \(X\) be \(P\)-convex for singular supports, and let \(\bar e\) be the polynomial with the complex conjugate coefficients. The principal part \(e\bar ep\) of the operator \(P(D)\bar e(D)\) has real coefficients. In \(\RR^n\setminus\{0\}\) it has the same zeros \(\xi\) as \(p\), and there its gradient is \(|e(\xi)|^2p'(\xi)\ne0\). So this operator is of real principal type, and the directions of its bicharacteristic lines are the vectors \(p'(\xi)\). Since \eqref{e:minimum} is true for these directions, \(P(D)\bar e(D)\) maps \(\cD'(X)\) onto itself \cite[Corollary~10.8.10]{HorII}, and so does \(P(D)\).
\end{proof}

\begin{remark}
For right inverses without errors there is a similar theorem of Braun, Meise and Taylor \cite[Theorem~1.1]{BMT00}: for \(m,n\ge2\) the operator \((P_m+Q)(D)\) has a right inverse on \(\RR^n\) for all polynomials \(Q\) of degree less than \(m\) if and only if it is of principal type, a multiple of \(P_m\) has real coefficients, and every irreducible factor of \(P_m\) has a zero in \(\RR^n\setminus\{0\}\). A factorization as in (b) occurs in a theorem of Langenbruch \cite{Lan90}: if \(P(D)\) has a right inverse on the space of the tempered distributions, then \(P\) is the product of a polynomial without real zeros and a real polynomial.
\end{remark}

The proof of (a) \(\Rightarrow\) (b) also gives a necessary condition for all operators.

\begin{proposition}\label{prop:simplefactors}
Suppose that \(P(D)\) has a right inverse modulo smooth functions on some nonempty open set. If \(f\) is an irreducible factor of \(P_m\) with \(f(\theta_0)=0\) and \(P_m'(\theta_0)\ne0\) for some \(\theta_0\in\RR^n\setminus\{0\}\), then a multiple of \(f\) has real coefficients.
\end{proposition}

\begin{proof}
There is a closed ball \(B\) in the unit sphere with the centre \(\theta_0/|\theta_0|\) on which \(P_m'\ne0\). As in the last proof all localizations of \(P\) in the directions \(\theta\in B\) are constant or multiples of \eqref{e:principallocalization}. The first part of the proof of necessity in Theorem~\ref{thm:main} can be used for each of them. In the second part we consider only points \(z\) with \(\re z/|\re z|\in B\). It shows that there is a number \(M\) such that \eqref{e:linelocalization} is true for all localizations that are not constant and belong to directions in the interior of \(B\). The proof of (a) \(\Rightarrow\) (b) in Corollary~\ref{cor:principal} uses only these localizations.
\end{proof}

\section{Schr\"odinger's operator}\label{sec:schroedinger}

Let \(P(\tau,\xi)=\tau+|\xi|^2\) for \((\tau,\xi)\in\RR\times\RR^d\). We have
\[
P(\tau+\sigma,\xi+\zeta)=P(\tau,\xi)+\sigma+2\langle\xi,\zeta\rangle+\langle\zeta,\zeta\rangle .
\]
If \(|\xi|\to\infty\), \(\xi/|\xi|\to e\) and \(P(\tau,\xi)/|\xi|\) has a limit \(2\beta\in\RR\), then this polynomial in \((\sigma,\zeta)\), divided by \(2|\xi|\), converges to \(\langle e,\zeta\rangle+\beta\). In all other cases the localizations are constant. So the condition in Theorem~\ref{thm:main} is satisfied with \(M=0\), and the vectors \(a\) in \eqref{e:linelocalization} are the vectors \((0,e)\) with \(|e|=1\).

\begin{proof}[Proof of Theorem~\textup{\ref{thm:schroedinger}}]
(c) \(\Rightarrow\) (a) and (b). Let all sets \(X_t\) be convex, let \(x\) and \(x'=x+r(0,e)\) be points of \(X\), and let \(\delta=\min(d_X(x),d_X(x'))\). If \(|w|<\delta\), then \(x+w\) and \(x'+w\) belong to \(X\) and to the same time, and so the segment between them is contained in \(X\). Hence \(d_X\ge\delta\) on \([x,x']\), and \eqref{e:minimum} is true. By Section~\ref{sec:sufficiency} (a) is true, and \(X\) is \(P\)-convex for singular supports. It also follows that \(\min_Kd_X=\min_{\partial K}d_X\) for all compact sets \(K\ne\varnothing\) in \(\{t\}\times X_t\), where \(\partial K\) is the boundary in \(\{t\}\times\RR^d\). These are the characteristic hyperplanes of \(P\), and the real zeros of \(P_m=|\xi|^2\) form a line. By \cite[Corollary~5]{Kal19}, see also \cite[p.~53, Remark]{HorII}, \(X\) is \(P\)-convex for supports. So \(P(D)\) maps \(\cD'(X)\) onto itself \cite[Corollary~10.7.10]{HorII}.

Each of the conditions (a) and (b) implies that \(X\) is \(P\)-convex for singular supports. We show that this implies (c). By \cite[Corollary~11.3.2]{HorII} \eqref{e:minimum} is true for the vectors \(a=(0,e)\). Let \(\gamma:[0,1]\to X_t\) be a continuous curve, let \(c>0\) be the minimum of \(d_X\) on \(\{t\}\times\gamma\), and let \(I\) be the set of all \(s\in[0,1]\) such that the segment from \(\gamma(0)\) to \(\gamma(s)\) is contained in \(X_t\). This set is open in \([0,1]\), and \(0\in I\). By \eqref{e:minimum} \(d_X\ge c\) on these segments. So \(I\) is also closed, and \(1\in I\). Hence all components of the sets \(X_t\) are convex.

Let \(Z\) be the set of all these components for all \(t\), with the quotient topology of \(X\). Since the components are connected by curves and \(X\) is open, the components that meet a product \(I\times B\subseteq X\) of an open interval and a ball form an open subset of \(Z\), and \(t\) maps it homeomorphically onto \(I\). \(Z\) is a Hausdorff space. For let \(x_1\) and \(x_2\) belong to the components \(C_1\) and \(C_2\) of \(X_{t_0}\). If there are \(t_j\to t_0\) such that \(x_1\) and \(x_2\) belong to the same component of \(X_{t_j}\), then the segments between \((t_j,x_1)\) and \((t_j,x_2)\) are contained in \(X\). By \eqref{e:minimum} the same is true for \(t_0\), and so \(C_1=C_2\). Hence \(Z\) is a connected one-dimensional manifold, and \(t\) is a local homeomorphism from \(Z\) to \(\RR\). It has no maximum. So \(Z\) is not compact, and it is homeomorphic to \(\RR\). Then \(t\) is injective on \(Z\). This means that all sets \(X_t\) are connected, and (c) is true.
\end{proof}

\begin{remark}\label{rem:explicit}
For Schr\"odinger's operator there is a simple proof of (c) \(\Rightarrow\) (a) that uses only Theorem~\ref{thm:FW}. Let all sets \(X_t\) be convex, let \(K\subset X\) be compact and \(K_t=\{x:(t,x)\in K\}\), and let \(K'\) be the union of all products of \(\{t\}\) and the convex hull of \(K_t\). This is a compact subset of \(X\). Let \(y\in X\setminus K'\). We may assume that \(y=0\). Then \(0\) does not belong to the convex hull of \(K_0\). So there are a unit vector \(e\in\RR^d\) and a number \(c\in(0,1)\) with \(\langle x,e\rangle\le-2c|x|\) for all \(x\in K_0\). Let \(\alpha\in C^\infty(\RR^d\setminus\{0\})\) be homogeneous of degree \(0\) with \(\alpha(\xi)=1\) for \(\langle\xi,e\rangle\ge c|\xi|\) and \(\alpha(\xi)=0\) for \(\langle\xi,e\rangle\le-c|\xi|\), and let \(F\) be the distribution on \(\RR\times\RR^d\) whose Fourier transform with respect to \(x\) is
\[
\hat F(t,\xi)=i\alpha(\xi)\,e^{-it|\xi|^2}\quad(t>0),\qquad\hat F(t,\xi)=-i\bigl(1-\alpha(\xi)\bigr)e^{-it|\xi|^2}\quad(t<0).
\]
The jump of \(\hat F\) at \(t=0\) is \(i\). So \((D_t+|\xi|^2)\hat F=\delta(t)\), and \(P(D)F=\delta\). The gradient of the phase \(\langle x,\xi\rangle-t|\xi|^2\) with respect to \(\xi\) is \(x-2t\xi\). If \(t\ne0\), then \(|x-2t\xi|\ge|t\xi|\) for large \(|\xi|\), and partial integrations show that \(F\) is smooth for \(t\ne0\). In the support of \(\hat F\) we have \(\langle t\xi,e\rangle\ge-c|t\xi|\). So if \(x\) is close to \(K_0\), then the angle between \(x\) and \(t\xi\) has a positive lower bound there, and \(|x-2t\xi|\ge c'(|x|+|t\xi|)\) with a number \(c'>0\). Now partial integrations show that near \(\{0\}\times K_0\) all derivatives of \(F\) have limits for \(t\to0\) from both sides. The difference of the two limits of \(\partial_t^jF\) is \(i(i\Delta)^j\delta(x)\), and this is \(0\) near \(K_0\). Hence \(F\) is smooth near \(K\). For \(d=1\) the function \(\alpha\) is the characteristic function of a half-line.
\end{remark}

\section{Other operators}\label{sec:other}

If some localizations are not polynomials in one linear form, then we have no complete answer. Products of operators are simple: \(P_1(D)P_2(D)\) has a right inverse modulo smooth functions on \(X\) if and only if both \(P_1(D)\) and \(P_2(D)\) have one. For if \(P_i(D)R_i=1+S_i\), then \(P_1(D)P_2(D)R_2R_1=1+S_1+P_1(D)S_2R_1\). And if \(P_1(D)P_2(D)R=1+S\), then \(P_2(D)R\) and \(P_1(D)R\) are right inverses modulo smooth functions of \(P_1(D)\) and \(P_2(D)\). The method of Section~\ref{sec:sufficiency} can also be used if the localizations are products of real linear forms.

\begin{proposition}\label{prop:products}
Suppose that there is a number \(M\) such that every localization of \(P\) at infinity that is not constant has the form
\[
Q(\zeta)=c\prod_{j=1}^k\bigl(\langle a_j,\zeta\rangle+\beta_j\bigr)
\]
with \(c,\beta_j\in\CC\), \(a_j\in\RR^n\), \(|a_j|=1\) and \(|\im\beta_j|\le M\). Then \(P(D)\) has a right inverse modulo smooth functions on every convex open set \(X\subseteq\RR^n\).
\end{proposition}

\begin{proof}
Let \(K\subset X\) be compact and not empty, let \(K'\) be its convex hull, and let \(y\in X\setminus K'\). We may assume that \(y=0\). There are a unit vector \(e\) and a number \(\delta_0>0\) with \(\langle x,e\rangle\le-2\delta_0\) for \(x\in K\). We choose \(\eps>0\) such that \(\langle x,e'\rangle\le-\delta_0\) for \(x\in K\) and all unit vectors \(e'\) with \(|e'-e|\le\eps\). Finitely many hyperplanes through \(0\) do not contain all these vectors \(e'\). So by compactness there is a \(c_0>0\) such that for all unit vectors \(a_1,\dots,a_k\) with \(k\le m\) there is one of these \(e'\) with \(|\langle a_j,e'\rangle|\ge c_0\) for all \(j\). For every localization \(Q\) that is not constant we take such a vector \(e_Q\) for the vectors \(a_j\) that belong to \(Q\), and we choose their signs such that \(\langle a_j,e_Q\rangle\ge c_0\). Let \(\Gamma'(Q)\) be the cone of all sums \(\sum_jt_ja_j\) with \(t_j\ge0\), and let \(\eta_0=-(M+1)c_0^{-1}e_Q\). If \(\langle x,\eta\rangle\le0\) for all \(x\in\Gamma'(Q)\) and \(|\vartheta|<1\), then the imaginary parts of all factors of \(Q(\xi+i(\eta+\eta_0+\vartheta))\) are negative for \(\xi\in\RR^n\). So by \cite[Theorem~4.5]{Hor70} there is a fundamental solution \(F\) of \(P(D)\) that is smooth outside of the closure of the union of \(\{0\}\) and all these cones. Since \(\langle x,e_Q\rangle\ge0\) in \(\Gamma'(Q)\), the distance of this set from \(K\) is at least \(\delta_0\). So \(F\) is smooth near \(K\), and we get the condition in Theorem~\ref{thm:FW}.
\end{proof}

For example, let \(P(\zeta)=\zeta_1\zeta_2\zeta_3+\zeta_1^3+\zeta_2^3\) in \(\RR^3\). In the directions \((0,0,\pm1)\) the localizations that are not constant are multiples of \((\zeta_1+\alpha_1)(\zeta_2+\alpha_2)\) and of \(\langle a,\zeta\rangle+\beta\) with \(\alpha_1,\alpha_2,\beta\in\RR\) and \(a\in\RR^3\). At all other real zeros \(\theta\ne0\) of \(P\) we have \(P'(\theta)\ne0\), and the localizations are constant or multiples of \(\langle P'(\theta),\zeta\rangle+\beta\) with \(\beta\in\RR\). So \(P(D)\) has a right inverse modulo smooth functions on every convex open set in \(\RR^3\).

The propagation of singularities gives operators that have none. For a vector space \(W\) let \(\sigma_P(W)\) be the infimum over \(t>1\) and over all localizations \(Q\) of \(P\) at infinity of the quotient of the maxima of \(|Q|\) in \(\{w\in W:|w|\le t\}\) and in \(\{w\in\RR^n:|w|\le t\}\). This is the number in \cite[(11.3.2)]{HorII}. We call the vector spaces \(V\) with \(\sigma_P(V^\perp)=0\) the \emph{carriers} of \(P\), as in \cite{Sing}: if \(P(D)u\) is smooth and \(u\) is not, then the singular support of \(u\) contains a component of \((x+V)\cap X\) for some \(x\in X\) and some carrier \(V\) \cite[Theorem~1.2]{Sing}.

\begin{theorem}\label{thm:partly}
Suppose that \(P(D)\) is not hypoelliptic, and that there is a vector space \(V_0\) of dimension \(k\ge2\) that is contained in all carriers of \(P\). Then \(P(D)\) has no right inverse modulo smooth functions on any nonempty open set \(X\subseteq\RR^n\).
\end{theorem}

For example, let \(2\le k<n\) and \(P(\xi)=p(\xi_1,\dots,\xi_k)\) with an elliptic polynomial \(p\) on \(\RR^k\) that is not constant. Then every carrier of \(P\) contains \(\RR^k\times\{0\}\) \cite[Lemma~8]{Kal19}. For \(P(D)=\partial_1^2+\partial_2^2\) in \(\RR^3\) we get the example of Frerick and Wengenroth, and the proof is a generalization of theirs. For right inverses without errors Cohoon \cite[Corollary~1]{Coh71} proved a similar theorem, with the characteristic hyperplanes in place of the carriers. The operator \(-\Delta_x\) on \(\RR\times\RR^d\) has no right inverse modulo smooth functions if \(d\ge2\), but it is the principal part of Schr\"odinger's operator, which has one. For right inverses without errors this is not possible: if \(P(D)\) has a right inverse on \(\RR^n\), then so does \(P_m(D)\) \cite[Lemma~4.10]{MTV90}.

\begin{proof}
We may assume that \(V_0=\RR^k\times\{0\}\), and we write \(x=(x',x'')\). \emph{Let \(B'\), \(B''\) and \(B_1'\subseteq B'\) be open balls, and let \(u\in\cD'(B'\times B'')\) be smooth in \(B_1'\times B''\). If \(P(D)u=0\), then \(u\) is smooth.} By \cite[Corollary~11.3.7]{HorII} this is so if every hyperplane that is parallel to a carrier of \(P\) and meets \(B'\times B''\) also meets \(B_1'\times B''\). Since the carrier contains \(V_0\), such a hyperplane contains \(\RR^k\times\{x''\}\) for some \(x''\in B''\), and so this is true.

Suppose that \(P(D)\) has a right inverse modulo smooth functions on \(X\). Let \(p=(a,b)\in X\), let \(K\subset X\) be a compact neighbourhood of \(p\), and let \(K'\) be as in Theorem~\ref{thm:FW}. The component \(U\) of \(a\) in the open set \(\{x':(x',b)\in X\}\) is not contained in the compact set of all \(x'\) with \((x',b)\in K'\). So there is a \(y=(y',b)\notin K'\) with \(y'\in U\). Let \(U_1\) be a connected open set that contains \(a\) and \(y'\) and whose closure is a compact subset of \(U\), and let \(F\) be the distribution in Theorem~\ref{thm:FW} for \(y\) and a neighbourhood \(L\) of \(U_1\times\{b\}\). It is smooth near \(p\).

Let \(x'\in U_1\setminus\{y'\}\). Since \(k\ge2\), we can connect \(a\) and \(x'\) by finitely many balls in \(U_1\setminus\{y'\}\) such that each of them meets the next one. By what we have proved \(F\) is smooth in the product of each of these balls with a small ball with the centre \(b\), and so \(F\) is smooth near \((x',b)\). If \(x''\ne b\) is close to \(b\), then we can also use balls that contain \(y'\), together with small balls with the centre \(x''\). So there is a neighbourhood of \(y\) in which \(F\) is smooth outside of \(y\). If \(\psi\) is a test function with support near \(0\) that is \(1\) near \(0\), then \(E_1(x)=\psi(x)F(x+y)\) is smooth outside of \(0\), and \(P(D)E_1=\delta+\gamma\) with \(\gamma\in C_c^\infty(\RR^n)\). Since \(P(D)\) is not hypoelliptic, there is a distribution \(u\) on \(\RR^n\) with \(P(D)u=0\) that is not smooth \cite[Theorem~11.1.5]{HorII}. But \(0=E_1*P(D)u=u+\gamma*u\), and so \(u\) is smooth. This is a contradiction.
\end{proof}

\end{document}